\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\D}{\mathbb D}
\title{Sharp finite-window reflection criteria from joint calibrated Laplace responses}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{25 December 2026. Revision 2}
\begin{document}
\maketitle
\begin{abstract}
A lower group delay or a nonzero prompt reflection coefficient does not ensure a uniformly observable echo under finite receiver time. We give an exact alternative for a scalar causal contractive signal port: one calibrated interior Laplace value \(R(\sigma)=z\) determines precisely the attainable matched-amplitude disk in a window of length \(T\), with pseudohyperbolic radius \(e^{-\sigma T}\). A single prescribed truncated exponential input and matched output attains the minimax separation of two such calibrated classes; whenever the disks overlap, passive delay-network realizations give identical complete receiver records for every causal input in the window. In particular, for reflection with \(|R(\sigma)|\ge r\) versus transparency, the optimal guaranteed amplitude is \(\max(0,(r-e^{-\sigma T})/(1-r e^{-\sigma T}))\), and the squared norm has the corresponding squared value. We derive exact bounded-error thresholds, show how to approximate the calibration with finite observations, and extend the criterion to the known dispersive propagation factor of a massive Klein--Gordon signal port via a causal, quantitatively bounded inverse. For joint anchors we additionally prove an exact Pick blind-time criterion, a single certifying waveform whenever it fails, and matching linear onset for every strictly feasible nonzero anchor vector. These are finite-time results for calibrated linear amplitude ports, not a claim about all microscopic scattering boundaries or strict band-limited pulses.
\end{abstract}

\section{Motivation and physical contract}
The group-delay peak of a waveform is fundamentally different from its information onset; direct optical studies have examined this distinction \cite{stenner}. In a previous fixed massive Klein--Gordon mirror/transparent comparison \cite{prior}, a calibrated local response distinguished the chosen standard reflecting mirror. A later scope correction \cite{scope} showed that a passive sum of a prompt and a delayed copy can have arbitrarily large positive group delay while keeping an order-one prompt return. A separate Robin comparison \cite{gain} pointed out that unknown gain without a positive lower bound destroys uniform discrimination. Neither statement determines an exact finite-time robust reflection criterion over an entire passive class.

We use a scalar causal, time-translation invariant signal port with initially zero stored input. Its input/output operator \(C_R\) on \(\mathcal H=L^2(0,\infty)\) is contractive, with transfer function \(R\) analytic on the right half-plane and \(|R(s)|\le1\). In the Laplace representation this is multiplication by a Schur function; we also allow complex quadrature envelopes. Real signals are obtained by restricting \(R(\bar s)=\overline{R(s)}\). Causal linear contractions and their analytic transfer functions are a standard setup in system and operator theory \cite{sarason,jacob}. The resource norm is the actual normalized port's squared \(L^2\) signal norm, not a general Klein--Gordon stress-energy integral. A pure propagation delay is subtracted from time labels before the analysis.

Let \(P_T\) project onto \(L^2(0,T)\) and let \(A_T(R)=P_TC_RP_T\) restricted to that subspace. A launch \(f\) of norm at most one supported in \([0,T]\) produces the complete observation \(A_T(R)f\). There is no incoming signal before zero. Inputs after \(T\) cannot change the record. The calibrated quantity is the actual interior Laplace value \(R(\sigma)\) at fixed \(\sigma>0\), not the phase derivative on the frequency axis. Define
\[
  a=e^{-\sigma T},\quad
  f_\sigma(t)=\sqrt{\frac{2\sigma}{1-a^2}}\,e^{-\sigma t}\mathbf1_{[0,T]}(t),
  \quad y(R)=\langle f_\sigma,C_R f_\sigma\rangle .
\]
The same fixed waveform and the same complex matched amplitude are used for every candidate. The results below also hold for real anchors and real ports by taking real waveforms; in that case the attainable set is the real interval in the displayed disk.

\section{Exact accessible disk and its realization}

\begin{theorem}[One matched amplitude, exact disk]
For every prescribed \(z\in\overline{\D}\) the set of all \(y(R)\) for causal Schur transfers with \(R(\sigma)=z\) is exactly
\begin{equation}
 {\cal E}_a(z)=\left\{y\in\overline{\D}:
  |z-y|\le a|1-\bar y z|\right\}
 =\{y: |y-c_z|\le d_z\},
 \label{disk}
\end{equation}
where
\[
 c_z=\frac{(1-a^2)z}{1-a^2|z|^2},\qquad
 d_z=\frac{a(1-|z|^2)}{1-a^2|z|^2}.
\]
Moreover each point \(y\) of this disk is attained by a passive transfer whose entire finite-window operator is \(A_T=yI\).
\end{theorem}
\begin{proof}
Use the inner product linear in the second argument. The normalized full exponential \(k(t)=\sqrt{2\sigma}\,e^{-\sigma t}\) is an eigenvector of \(C_R^*\) with eigenvalue \(\bar z\), since \(\langle k,C_R f\rangle=R(\sigma)\langle k,f\rangle\) for all \(f\). Decompose it as \(k=\sqrt{1-a^2}\,e_0+a e_1\), with \(e_0=f_\sigma\) and \(e_1=a^{-1}(I-P_T)k\). Causality ensures \(C_R^*\) preserves \(P_T\mathcal H\). Thus compression of \(C_R^*\) to the span of these two orthonormal vectors is a contractive triangular matrix
\[
 M=\begin{pmatrix}\bar y & b\\0&\bar z\end{pmatrix},
 \qquad b=(\bar z-\bar y)\sqrt{1-a^2}/a .
\]
The second diagonal and the off-diagonal entries follow by compressing the exact eigenvector relation; no invariant-subspace assumption about the two-dimensional span itself is needed. Positivity of \(I-M^*M\) gives
\[
 |b|^2\le(1-|y|^2)(1-|z|^2).
\]
Using \(|1-\bar y z|^2=|z-y|^2+(1-|y|^2)(1-|z|^2)\) yields \eqref{disk}; completing the square gives its center and radius.

For \(|y|<1\) and \(y\) in the disk, put
\[
 \beta=\frac{z-y}{a(1-\bar y z)},\qquad
 R_{z,y}(s)=\frac{y+\beta e^{-sT}}{1+\bar y\beta e^{-sT}} .
 \label{realization}
\]
Then \(|\beta|\le1\), so this is a Schur transfer by the disk automorphism. Its value at \(\sigma\) is \(z\). The absolutely norm-convergent geometric expansion of the denominator gives \(C_{R_{z,y}}=yI\) plus operators whose delays are at least \(T\), so on the observation interval its entire response is \(yI\). The case \(|y|=1\) implies \(z=y\) and the constant transfer suffices. The construction is real for real \(z,y\).

For completeness this is a passive delay network, not merely an interpolation formula. Let \(q=\sqrt{1-|y|^2}\), send input \(x\) and feedback \(v\) through
\[
 \begin{pmatrix}o\\w\end{pmatrix}
 =
 \begin{pmatrix}y&q\\q&-\bar y\end{pmatrix}
 \begin{pmatrix}x\\v\end{pmatrix},\qquad
 v(t)=\beta w(t-T)\mathbf1_{t\ge T}.
\]
The matrix is unitary, the delayed attenuation is contractive, and zero initial state enforces the causal recursion. Eliminating the internal signal gives exactly \(R_{z,y}\). Conservation at the coupler and attenuation/storage in the loop imply the prefix energy inequality. This verifies the realizability demanded for the converse.
\end{proof}

\section{Minimax discrimination of calibrated classes}
For two fixed distinct interior anchors \(z_0,z_1\), set
\begin{equation}
 G_T=[|c_{z_0}-c_{z_1}|-d_{z_0}-d_{z_1}]_+.
 \label{gap}
\end{equation}
Here and below \([x]_+=\max(x,0)\).
\begin{theorem}[Exact causal receiver gap]
With a unit-norm launch and complete finite-window record, the best guaranteed distance between the two calibrated classes is precisely \(G_T\):
\[
 \sup_{\norm f\le1}\ \inf_{\substack{R_j(\sigma)=z_j\\ \norm{R_j}_\infty\le1}}
 \norm{A_T(R_1)f-A_T(R_0)f}=G_T.
\]
The prescribed \(f_\sigma\) attains it already with a single matched-amplitude readout. If \(G_T=0\), there exist two fixed passive devices giving the same action on all launches supported in the receiver window, not just aliases designed after a launch is chosen.
\end{theorem}
\begin{proof}
The measured \(y_j\) lie in their disks, whose minimum Euclidean distance is \(G_T\). The norm of the full record difference is at least its projection on \(f_\sigma\). Conversely take closest disk points \(y_0,y_1\) (a common point when the disks intersect). The realization in the preceding theorem makes their prefix operators precisely \(y_jI\). Their record distance for any unit launch is at most \(|y_1-y_0|=G_T\). Both devices are fixed in advance. This establishes the result for deterministic and randomized launches; the latter cannot improve a hard worst-case separation. Multiple launches within the same window or independent reset trials with arbitrary individually bounded unit energy do not remove the exact overlap. In a real system with real anchors the closest points or overlap can be chosen on the real line.
\end{proof}

An identical argument works for two compact sets of possible calibrated anchor values: replace each disk by the union of disks over that set, and take their minimum distance. The extremizing anchor pair and two passive devices exist by compactness. In particular finite calibration uncertainty is not an additional unmodeled assumption.

If the null is the specific transparent device \(R=0\), not the entire class with anchor zero, while the alternative only requires \(|R(\sigma)|\ge r>0\), the exact result is especially simple:
\begin{corollary}[Transparency versus uncertain reflection]
For \(0<r\le1\), the optimal guaranteed reflected amplitude norm is
\begin{equation}
 K(T,r)=\left[\frac{r-a}{1-ra}\right]_+ .
 \label{K}
\end{equation}
The optimal worst-case squared received norm is \(K(T,r)^2\). A uniform strictly positive reflection certificate exists precisely when \(\sigma T>\log(1/r)\).
\end{corollary}
\begin{proof}
The closest point to zero in \({\cal E}_a(z)\) has norm \(\max(0,(|z|-a)/(1-a|z|))\), monotonically increasing in \(|z|\). The single matched amplitude therefore gives the lower bound. The device \(R_{r,K}\) realizes \(K I\) if \(r>a\); if \(r\le a\) a pure delayed copy \(R(s)=(r/a)e^{-sT}\) has zero record. Squaring the nonnegative norm preserves the minimax.
\end{proof}
For the two-uncertain-anchor problem, exact blind time is equivalently described by intersection of two pseudohyperbolic disks with radius \(a\); formula \eqref{gap} suffices for direct evaluation, with no assumption about phase. A useful small-excess limit of \eqref{K} at \(T_0=\sigma^{-1}\log(1/r)\), for \(r<1\), is \(K(T_0+\tau,r)=\sigma r\tau/(1-r^2)+O(\tau^2)\). Thus a nonzero Laplace anchor is not by itself an immediate echo guarantee.

\section{Bounded errors, unknown gain, and calibration cost}
Suppose the actual observed record is perturbed by an arbitrary additive vector of \(L^2(0,T)\) norm at most \(\delta\) per unit-norm launch. Under the two-anchor contract there is a uniformly correct deterministic classifier if \(G_T>2\delta\): use distances of the matched amplitude to the two disk sets and their \(\delta\)-neighborhoods. Conversely if \(G_T\le2\delta\) the two fixed extremizing devices yield a common midpoint record for every allowed launch, including adaptive choices. Hence the worst probability of error cannot be less than \(1/2\) for any classifier on that noise contract, by using a fair prior on the two fixed worlds and matching transcripts under the same private seed. This applies to any number of independent reset trials under the stipulated arbitrary bounded errors; it is not an independent statistical averaging model. It also applies to the transparent-null contract with \(G_T\) replaced by \(K\).

For transparency versus reflection with an unknown positive constant gain \(g\in[g_-,g_+]\), replace \(K\) by \(g_-K\) for both the lower certificate and the matching adversary (choose gain \(g_-\)). If only positivity, not a strictly positive lower bound, is known, any positive deterministic error destroys uniform distinguishability, consistent with the earlier Robin example \cite{gain}. This does not imply a literally zero gain in the physical device.

The truncated exponential is a causal finite-energy waveform, not a strictly band-limited one. Every fixed \(f_\sigma\) is approximable in norm by normalized smooth compactly supported real functions in \((0,T)\). Contractivity gives a uniform matched-amplitude change of at most twice the input norm difference if the same approximate matched filter is used. Thus every strict discrimination margin survives smooth causal source and readout approximation, and the optimal supremum over those smooth waveforms equals the stated gap. We do not assert equality for a strictly band-limited waveform with a nonzero prehistory.

The anchor itself must be calibrated. If an external calibration uses the same observable over a larger time \(L\), its normalized truncated-exponential amplitude \(y_L\) obeys \(|z-y_L|\le e^{-\sigma L}|1-\bar y_L z|\le2e^{-\sigma L}\), by the first theorem. In the presence of additional calibrated amplitude error \(\eta\), this gives an explicit anchor-confidence disk of radius \(2e^{-\sigma L}+\eta\) intersected with \(\overline\D\). It is then the union-of-disks criterion, not an exact-value promise, that applies to the scientific receiver. The long calibration time is a separate resource; it is not inferred from the shorter echo window. For example \(r=1/2\), \(\sigma T=\log 4\) gives \(K=2/7\), and the noiseless sharp worst reflected norm square is \(4/49\), before allowing propagation or gain losses.

\section{Why prompt amplitude, group delay and full magnitude do not suffice}
For any \(D>0\), the passive transfer
\[
 R_D(s)=\tfrac13(1+2 e^{-sD})
\]
has physical prompt amplitude \(1/3\). On the boundary \(s=-i\omega\) its phase derivative is \(D(4+2\cos D\omega)/(5+4\cos D\omega)\ge 2D/3\). But if \(D>T\), the complete early operator is exactly \(I/3\). Thus group delay alone cannot impose a blank, as in \cite{scope}. Conversely a pure delay arbitrarily longer than \(T\) has lossless frequency magnitude one yet is exactly blank. The absence of a group-delay bound is not a failure of causality.

Even a fixed nonzero prompt atom does not ensure a uniform observable margin without a scale constraint on the rest of the response. Consider
\[
 R_\Lambda(s)=s/(s+\Lambda),\qquad \Lambda>0.
\]
This is Schur, has prompt delta of coefficient one, and a compensating causal kernel \(-\Lambda e^{-\Lambda t}\mathbf1_{t\ge0}\). For any fixed finite-energy input its output tends in norm to zero as \(\Lambda\to\infty\): on the frequency axis the transfer tends pointwise to zero while bounded by one, so Plancherel and dominated convergence apply. This also gives any fixed finite menu arbitrarily small records. Yet for every fixed \(\Lambda\) the prefix operator norm is one: modulate a nonzero compactly supported unit waveform by increasingly high frequency, for which the full output converges to that waveform in norm, and hence so does its prefix. This example separates the order of the two optimizations (one fixed launch for unknown device versus optimally tailored launch for each device). The Laplace-anchor condition excludes this alias because \(R_\Lambda(\sigma)\to0\). It also excludes arbitrary delays. No device-specific interpretation of a group delay as a support delay is used.

\section{A massive propagation factor: exact geometric delay and bounded inverse}
We now retain the original massive setting in a precisely defined signal-port cascade. Let the known propagation factor on the source-to-boundary-to-receiver path of geometric duration \(b>0\) be
\begin{equation}
 G_b(s)=e^{-b\sqrt{s^2+m^2}},\qquad \Re s>0,
 \label{prop}
\end{equation}
in units with propagation speed one, for a free one-dimensional massive Klein--Gordon signal. This is obtained by Laplace transforming the zero-initial-field wave equation in a homogeneous region, where the outgoing spatial solution of the transformed equation has the decaying factor \(e^{-x\sqrt{s^2+m^2}}\); the two known propagation distances add. The incident amplitude here is the prescribed outgoing boundary-signal amplitude, and the return is measured in that same linear amplitude normalization. We use a scalar contractive reflection port in cascade, not an assertion that every microscopic KG boundary is contractive for this amplitude, nor that a Green function for an arbitrary local bulk source has exactly \eqref{prop}. In particular other source or detector coupling factors require their own calibration.

Factor \(G_b=e^{-bs}D_b(s)\), with
\[
 D_b(s)=\exp[-b(\sqrt{s^2+m^2}-s)].
\]
For \(s=x+iy\), \(x>0\), the principal root obeys
\[
 x\le \Re\sqrt{s^2+m^2}\le\sqrt{x^2+m^2}\le x+m.
\]
The first inequality follows by squaring the explicit formula for the real part, using
\(|s^2+m^2|^2=(x^2+y^2-m^2)^2+4m^2x^2\); the middle inequality uses \(|s^2+m^2|\le|s|^2+m^2\). Thus \(D_b\) and \(D_b^{-1}\) are bounded holomorphic on the half-plane, with uniform norms respectively at most \(1,e^{bm}\). They define causal bounded signal operators. The factor \(e^{-bs}\) is precisely a delay of duration \(b\); all echoes have no support before \(b\) for causal launches.

For observations of length \(T\) after the geometric front, let \(D_{b,T}=P_TC_{D_b}P_T\). By causality its inverse on the finite interval is \(P_TC_{D_b^{-1}}P_T\); multiplication of compressed causal convolutions agrees with compression of the product. A short-window bound sharper than \(e^{bm}\) is
\begin{equation}
 \norm{D_{b,T}^{-1}}\le Q_{b,T}:=\exp\big(\min(bm,b m^2T/2)\big).
 \label{inv}
\end{equation}
Indeed \(\sqrt{s^2+m^2}-s\) is the Laplace transform of \(mJ_1(mt)/t\). This identity follows by differentiating in \(s\), using the Laplace transform of \(J_0\) and its derivative, then taking the zero limit at \(s\to+\infty\). The real integral representation of \(J_1\) bounds \(|J_1(u)|\le |u|/2\), so this kernel has \(L^1[0,T]\) norm at most \(m^2T/2\). The Volterra convolution exponential series for \(D_b^{-1}\) gives the claimed norm by the triangle inequality and Young's bound. It also gives \(\norm{D_{b,T}-I}\le e^{bm^2T/2}-1\).

\begin{theorem}[Massive cascade and actual error units]
In the cascade \eqref{prop} with immediate observation up to elapsed time \(b+T\), the exact noiseless blind threshold is unchanged from the pure-delay-subtracted port. The preprocessed record \(D_{b,T}^{-1}P_TC_{D_bR}f\) has exactly the previous feasible sets and gap \(G_T\) or \(K\). Under raw additive error \(\delta\) in \(L^2\), the same single launch and matched inverse readout succeeds whenever \(G_T>2Q_{b,T}\delta\) (or \(K>2Q_{b,T}\delta\)); \(G_T\le2\delta\) (or \(K\le2\delta\)) is an impossibility condition. Thus the optimal raw guaranteed distance lies in \([G_T/Q_{b,T},G_T]\) and analogously for \(K\), with a multiplicative loss tending to one for fixed \(b,m\) as the elapsed excess window tends to zero. If noise is specified in the de-dispersed record norm, the exact threshold is \(G_T>2\delta\) as before.
\end{theorem}
\begin{proof}
The causal inverse identifies the finite-window operator exactly. The lower raw gap follows from applying the inverse and its norm bound. The same two extremizing reflected prefix operators yield output difference \(D_{b,T}(y_1-y_0)f\); since \(D_{b,T}\) is contractive its norm is at most \(G_T\) for every unit launch. Raw midpoint perturbations show the impossibility under the stated error contract. A tighter sufficient scalar error factor is \(\norm{(D_{b,T}^{-1})^*f_\sigma}\) in place of \(Q_{b,T}\), directly from Cauchy--Schwarz. This does not assert an exact raw-noise constant for general dispersion.
\end{proof}

\section{Joint calibration: exact blind time and linear onset}
Several calibrated values impose a joint constraint on a common causal
transfer. Let $s_1,\dots,s_\ell$ be distinct right-half-plane points,
$z_j=R(s_j)$ actual data for one Schur transfer. We compare the
specific transparent null to the class $\mathcal S_z$ of all
transfers interpolating these data. In the scientific comparison,
the alternative is independently promised these values.
Let $F:\mathbb C^\ell\to L^2(0,\infty)$ send $c$ to
$\sum_j c_j k_j$, where $k_j(t)=e^{-\bar s_j t}$.
Write $Z=\operatorname{diag}(\bar z_j)$ and
\begin{align}
 K_{ij}&=(s_i+\bar s_j)^{-1},&
 Q_T&=[e^{-(s_i+\bar s_j)T}/(s_i+\bar s_j)]_{ij},\\
 G_T^{\rm pre}&=K-Q_T,&
 \mathcal P_T&=Q_T-Z^*KZ .
 \label{tailpick}
\end{align}
For $T>0$ both prefix and tail Gram matrices $G_T^{\rm pre},Q_T$
are definite by linear independence of the exponentials on
any positive-length interval. With $D_T=\operatorname{diag}(e^{-s_jT})$
the Hermitian matrix $\mathcal P_T$ is
\[
 D_T\left[\frac{1-w_i\bar w_j}{s_i+\bar s_j}\right]_{ij}D_T^*,
 \qquad w_j=e^{s_jT}z_j.
\]
The bracket is the ordinary Pick matrix for the shifted values.
Define the optimal guaranteed amplitude
\[
 \mathcal K_z(T)=\sup_{\|f\|\le1,\ f\in P_T\mathcal H}
 \inf_{R\in\mathcal S_z}\|A_T(R)f\|.
\]

\begin{theorem}[Exact joint criterion and one waveform]\label{joint}
If $\mathcal P_T\succeq0$, one admissible device has
$A_T(R)=0$ for every launch. If $\mathcal P_T\not\succeq0$,
a single fixed unit launch and matched readout separate all
calibrated devices from transparency with a strict positive margin.
In particular $\mathcal K_z(T)>0$ if and only if
$\mathcal P_T\not\succeq0$. For any $c$ with $c^*\mathcal P_Tc<0$,
put
\[
 u=P_TFZc,\quad v=P_TFc,\quad
 r_c=\sqrt{c^*(Q_T-Z^*Q_T Z)c},\quad
 L_c(T)=(\|u\|-r_c)/\|v\|.
\]
Both $u,v$ are nonzero and $L_c(T)>0$. The fixed
$f=u/\|u\|$, $g=v/\|v\|$ satisfy
\begin{equation}\label{jointwitness}
 \inf_{R\in\mathcal S_z}\Re\langle g,A_T(R)f\rangle\ge L_c(T).
\end{equation}
Bounded additive error $\delta$ permits a uniform decision
if $L_c(T)>2\delta$.
\end{theorem}
\begin{proof}
The classical Nevanlinna--Pick theorem \cite{pick,marshall}
supplies a Schur function $S(s_j)=w_j$ whenever
$\mathcal P_T\succeq0$. Then $R=e^{-sT}S$ is a causal contraction
with the original anchors and blank prefix.
One may choose a rational Schur interpolant followed by a delay;
causal contractivity is the defining condition of the allowed port,
not a microscopic KG boundary realization.

In the opposite direction $C_R^*F=FZ$ exactly. Causality
keeps $C_R^*P_TFc$ in the prefix. Contractivity on the tail gives
\[
 \|(I-P_T)Fc\|^2\ge \|C_R^*(I-P_T)Fc\|^2
 =\|P_TFZc-C_R^*P_TFc\|^2+\|(I-P_T)FZc\|^2.
\]
Hence $\|u-C_R^*v\|\le r_c$. The radicand is nonnegative
because $Q_T-Z^*Q_T Z=D_T(K-Z^*K Z)D_T^*\succeq0$ by
the original Pick condition. Moreover $\|u\|^2-r_c^2
=c^*(Z^*KZ-Q_T)c>0$ and $v\ne0$.
Projection of the ball inequality along $u/\|u\|$,
followed by adjunction and division by $\|v\|$, gives
\eqref{jointwitness}. This is an explicit waveform,
not merely separation of abstract operators.
\end{proof}

\paragraph{The critical time.}
For nonzero strictly feasible data $K-Z^*KZ\succ0$, let
\[
 T_*=\max\{T\ge0:\mathcal P_T\succeq0\}.
\]
This is finite and positive because $Q_T-Q_{T'}$ for $T<T'$
is the strictly positive Gram matrix on $(T,T')$, while
$Q_T\to0$. At $T_*$ the matrix is positive semidefinite singular.
The exact blank times are $T\le T_*$. For all-zero data
the null itself lies in the alternative; for singular original
Pick matrix with nonzero data the exact critical time is zero.

\begin{theorem}[Matching linear onset]\label{linear}
For nonzero strictly feasible anchor data, there are constants
$0<a_z\le b_z<\infty$ and $\tau_0>0$ such that
\[
 a_z\tau\le\mathcal K_z(T_*+\tau)\le b_z\tau
 \qquad(0<\tau<\tau_0).
\]
The lower certificate uses one fixed launch and readout; the
upper uses a single actual Schur device for each $\tau$
uniformly against every possible unit launch.
The deterministic noise threshold is of linear order in $\tau$,
not an exact numerical coefficient.
\end{theorem}
\begin{proof}
First rule out a higher-order tangency of the singular Pick
matrix. Let $M$ be the shifted Pick matrix at $T_*$.
The singular case of the classical Pick theorem
\cite{pick,marshall} gives a unique finite rational inner
interpolant of degree $r=\operatorname{rank}M<\ell$.
Write it $\zeta\prod_{j=1}^r b_{a_j}(s)$ with
$|\zeta|=1$, $\Re a_j>0$,
$b_a(s)=(s-a)/(s+\bar a)$. Its kernel is a sum of $r$
rank-one kernels by telescoping factors and using
\[
 \frac{1-b_a(s)\overline{b_a(t)}}{s+\bar t}
 =\frac{2\Re a}{(s+\bar a)(\bar t+a)}.
\]
Consequently the range of the evaluation matrix $M$ lies
in evaluations $p(s_i)/q(s_i)$ for
$q(s)=\prod_{j=1}^r(s+\bar a_j)$, $\deg p<r$.
The vector $\mathbf1$ cannot be in that range:
otherwise the monic polynomial $q-p$ of degree $r$ would
have $\ell>r$ distinct roots. This also holds for $r=0$.
Hermiticity gives $d\in\ker M$ with $\mathbf1^*d\ne0$.
Set $c=D_{T_*}^{-*}d$. Then $c\in\ker\mathcal P_{T_*}$.
Since $Q_T'=-v_Tv_T^*$, $(v_T)_i=e^{-s_iT}$,
\[
 -c^*\mathcal P_{T_*+\tau}c
 =\tau|v_{T_*}^*c|^2+O(\tau^2)
 =\tau|\mathbf1^*d|^2+O(\tau^2).
\]
The certificate in Theorem \ref{joint} equals
$-c^*\mathcal P_Tc/[(\|u\|+r_c)\|v\|]$.
The denominator tends to a strictly positive finite number:
$v\ne0$ and $u\ne0$ at $T_*>0$ (if $u=0$ then $Zc=0$ by
prefix definiteness, contradicting $c^*\mathcal P_{T_*}c=0$
and $Q_{T_*}\succ0$). Also $r_c=\|u\|$ there.
This proves the lower linear bound.

For the upper, let
\[
 \lambda(T)=\lambda_{\max}(Q_T^{-1/2}Z^*KZ Q_T^{-1/2}),
 \qquad b_T=\lambda(T)^{-1/2}.
\]
$\lambda(T_*)=1$ and $\lambda(T)>1$ above the boundary.
Local Lipschitz continuity of inverse square root on
positive definite matrices and of the largest eigenvalue
gives $1-b_T=O(\tau)$.
Since $Q_T-b_T^2Z^*KZ\succeq0$, the first theorem gives
a delayed device $R_{\rm del}$ with anchors $b_Tz$
and blank prefix at $T$.
Strict feasibility of the raw Pick matrix supplies a
fixed $\gamma>0$ with $(1+\gamma)z$ interpolable by
a Schur function $R_{\rm up}$. Take
$\eta=(1-b_T)/(1+\gamma-b_T)$.
The device $R=(1-\eta)R_{\rm del}+\eta R_{\rm up}$
is Schur and has the exact specified original anchors.
It is a parallel passive signal realization with split
and recombination amplitudes $\sqrt{1-\eta},\sqrt\eta$,
unused outputs terminated passively.
Its entire prefix operator is $\eta A_T(R_{\rm up})$,
with norm at most $\eta=O(\tau)$. For $\delta\ge\eta/2$,
this same device and the null can yield common midpoint
records even across adaptive reset launches.
\end{proof}

\paragraph{Genuinely joint example.}
Real nodes $s_1=1,s_2=2$, $z_1=z_2=1/2$ are strictly
feasible (constant transfer $1/2$).
Individually their blind times are $\log2$ and $(\log2)/2$.
At $T=(\log2)/2$ the shifted values $1/\sqrt2,1$
cannot belong to a common Schur function by maximum modulus.
Thus $T_*<(\log2)/2$: in a nonempty interval the separate
anchors both permit blank devices, while their common
calibration is guaranteed visible by one fixed waveform.
With $x=e^T$, the shifted Pick determinant has sign
$x^6-36x^4+64x^3-36x^2+16$.
Its first zero in $(1,\sqrt2)$ determines $T_*$;
strict monotonicity selects the crossing. The script
illustrates the root and the witness.
For all-real nodes and values the witness vectors can be
real. Averaging any interpolant with its conjugate-reflected
function also gives real passive devices with the same
anchors and blank-prefix conditions.

\paragraph{Known massive propagation and uncertain data.}
The invertible causal $D_{b,T}$ in the known massive cascade
does not change the joint blind criterion. Use inverse
adjoint readout for \eqref{jointwitness}; the raw guaranteed
amplitude is at least $L_c(T)/Q_{b,T}$.
The upper device from Theorem \ref{linear} has raw prefixed
norm no greater than $\eta$ by contractivity of propagation.
The matching linear onset therefore also holds in raw port
units with fixed $m,b$ at elapsed time $b+T_*$.
If calibration gives a compact set of feasible anchor vectors,
one vector with $\mathcal P_T\succeq0$ admits an exact alias.
Otherwise each strict single-waveform witness persists in a
neighborhood of its vector: retain the fixed launch and
readout and use continuity of $P_TFZc$ and $r_c$ in the
ball inequality. A finite subcover gives a fixed finite
menu with a positive uniform maximum margin. This does
not promise a single waveform for arbitrary uncertainty
sets, nor microscopic KG-boundary realizability.

\section{Conclusion}
The full passive uncertainty class has an exactly computable finite-time information boundary for one or several calibrated Laplace parameters. For multiple anchors we obtain matching linear onset, not the exact numerical coefficient. The converse devices match the whole receiver action, so using additional receiver channels that only reprocess the same amplitude, or choosing the source adaptively, cannot repair an overlap. More calibration, longer reception or a different physically justified constraint on the boundary is required. The distinction from an ideal mirror and from group-delay or frequency-magnitude heuristics is rigorous. The massive-cascade analysis retains the full known dispersion instead of replacing group arrival by support, but its extension to local bulk source/detector couplings, thermally occupied or quantum noise ports, and unknown dispersion is left open.

\appendix
\section{Self-contained scope of the motivating comparisons}
The historical comparisons cited in Section 1 were conclusion reports rather than published manuscripts. Only their qualitative implications are used here; the current theorems and constants have separate proofs above. For the fixed standard mirror comparison \cite{prior}, consider the one-dimensional massive retarded Green function $G(t,x)=\tfrac12\mathbf1_{t>|x|}J_0(m\sqrt{t^2-x^2})$ (the normalization follows by integrating the wave equation across the point source). On a Dirichlet half-line the image term at distance $x=d>0$ from the boundary is $-G(t,2d)$, whereas the full-line reference has no image term. Thus a common smooth nonnegative source and matched time-window test supported with time differences just above $2d$ where $J_0>0$ has a nonzero image response; the reference difference is exactly zero. This illustrates why a known standard mirror can be separated. The historical numerical margin was for its particular calibrated observable and is not needed or transferred. Neither the example nor the cited comparison supplies a calibrated microscopic receiver, strict bandwidth statement, or dynamical gravitational equivalence.

For the group-delay correction \cite{scope}, reinserting a known prompt delay $p$ in Section 5 gives impulses of amplitudes $1/3$ at $p$ and $2/3$ at $p+D$. A unit launch supported so the prompt copy is fully received before the late copy has early energy exactly $1/9$. A causal response supported at or after $T$ has a blank prefix for every causal launch; conversely testing causal compact approximate identities in distributions recovers the response on $(0,T)$ and hence its vanishing, including a prompt atom at zero. A strictly bandlimited nonzero output is entire in time and cannot vanish on an open interval, although its energy there may be very small. If a causal all-pass filter follows a fixed minimum-phase response, causality gives $P_{(-\infty,t]}C_{\rm ap}y=P_{(-\infty,t]}C_{\rm ap}P_{(-\infty,t]}y$ and isometry gives the prefix norm bound $\|P_{(-\infty,t]}C_{\rm ap}y\|\le\|P_{(-\infty,t]}y\|$. This does not bound a general finite window relative to the same window of the original output: pure delay can move a pre-window pulse into it. These facts justify the distinction between delay and finite-window information, without replacing the true contract used above.

For the unknown-gain Robin comparison \cite{gain}, a stable half-line Robin condition $\partial_x\phi(0)=\kappa\phi(0)$ with $\kappa\ge0$ has reflection transfer $R_\kappa=(q-\kappa)/(q+\kappa)$ in the outgoing boundary-signal normalization, $q=\sqrt{s^2+m^2}$ on the right half-plane. Indeed the incident and reflected factors have opposite normal slopes $q$ and $-q$. These transfers are Schur, have the same prompt limit $1$ as $s\to+\infty$, and different delayed parts for distinct $\kappa$. The difference is $2q(\kappa_2-\kappa_1)/[(q+\kappa_1)(q+\kappa_2)]$, which is nonzero for distinct stable coefficients. Multiplication of their reflected channels by gain zero gives identical observed records; if the positive gain is arbitrarily small, the norm of the difference is at most $2g$ for every unit launch by contractivity. Thus the infimum is zero even if exact zero gain is forbidden. A positive calibration floor is necessary for a uniform norm margin in this setting. This argument does not infer a Weyl readout or a microscopic detector from a signal-port gain. The current results use the stated calibrated port and do not depend on any invisible data or unproved claim from these reports.

\paragraph{Data availability.} No new empirical data are used. The manuscript source and illustrative diagnostic code accompany the paper.
\paragraph{AI disclosure.} This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}